\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[left=27mm,right=27mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{fancyhdr,microtype}
\usepackage{enumitem,xcolor}
\usepackage[colorlinks,linkcolor=red!72!black,citecolor=red!72!black,urlcolor=red!72!black]{hyperref}

\hypersetup{
 pdftitle={Serre modularity for GSp4 over Q with adequate residual image},
 pdfauthor={Lassina Dembélé, Luis V. Dieulefait, Nuno Freitas, Ariel Pacetti},
 pdfsubject={Symplectic Galois representations and automorphy lifting},
 pdfkeywords={Serre modularity, symplectic representations, compatible systems, automorphy lifting}}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\bF}{\overline{\mathbf{F}}}
\newcommand{\bQ}{\overline{\mathbf{Q}}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\PGSp}{\mathrm{PGSp}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rb}{\bar r}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\cY}{\mathcal{Y}}

\newcommand{\cW}{\mathcal W}
\newcommand{\unr}{\operatorname{unr}}
\newcommand{\End}{\operatorname{End}}
\title{Serre modularity for $\GSp_4$ over $\Q$\\
with adequate residual image}
\author{Lassina Demb\'el\'e\qquad Luis V. Dieulefait\qquad
Nuno Freitas\qquad Ariel Pacetti}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\Large\bfseries \@title\par}
    \vspace{.7em}
    {\normalsize\@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\begin{abstract}
Let $p$ be an odd prime and $\rb:G_\Q\to\GSp_4(\bF_p)$ a continuous
representation with multiplier $\bar\eps_p^{-3}$. Suppose that
$\rb|_{G_{\Q(\zeta_p)}}$ is absolutely irreducible with adequate image.
We prove that $\rb$ is modular.
\end{abstract}

\begingroup\small
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 11F80. Secondary 11F33, 11F55, 11R39, 11S25.\\
\textit{Keywords.} Serre modularity, symplectic representations,
compatible systems, automorphy lifting.
\par\endgroup

\section{Introduction}

Herzig and Tilouine \cite[Conjecture~1]{HT} conjecture that every
irreducible, motivically odd representation
$\operatorname{Gal}(\bQ/\Q)\to\GSp_4(\bF_p)$ has a Serre weight.
When ramification at $p$ is tame, they predict the set of regular
weights. We seek a cuspidal automorphic lift to $\GL_4$ of
symplectic type with trivial automorphic polarizing character.
We make no assertion about Serre weights or minimal level.

Write $G_F$ for the absolute Galois group of a field $F$. We use
arithmetic Frobenius and give the cyclotomic character $\eps_\ell$
weight one. We call $\rb:G_\Q\to\GSp_4(\bF_p)$ \emph{modular} if
it is the reduction on a stable lattice of a Tate twist of $W$,
where $(W,\eps_p^{-3})$ is automorphic over $\Q$ in the sense of
\cite[\S2.1]{BLGGT}. The corresponding representation of
$\GL_4(\mathbf A_\Q)$ is regular algebraic, cuspidal and self-dual.

\begin{thm}\label{thm:main}\label{thm:three}
Let $p$ be an odd prime, $k$ a finite field of characteristic $p$
and $\rb:G_\Q\to\GSp_4(k)$ a continuous representation.
Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the similitude character of $\rb$ is $\bar\eps_p^{-3}$,
\item $\rb|_{G_{\Q(\zeta_p)}}$ is absolutely irreducible with adequate image.
\end{enumerate}
Then $\rb$ is modular.
\end{thm}

In fact we obtain the lift without a Tate twist.

\begin{rem}\label{rem:hyp}
For $p\ge11$ absolute irreducibility in \textup{(ii)} implies
adequacy since $p>2\cdot4+1$ \cite[Remark~1.2]{DR}. For multiplier
$\bar\eps_p^{-3}\bar\chi^2$, apply the theorem to
$\rb\otimes\bar\chi^{-1}$ under \textup{(ii)} for that twist.
Twisting back by the Teichm\"uller lift of $\bar\chi$ introduces
its square in the polarization.
\end{rem}

Our proof uses two auxiliary primes. At a prime $u$ where $\rb$
is trivial we impose regular unipotent inertia. Purity forces
regular monodromy throughout the compatible system. A power of
Frobenius at $u$ gives a second prime $t$ at which we can impose
a tame type. The theorem of Khare, Larsen and Savin \cite{KLS}
then gives large residual images, even in characteristic three.
We change the type at two by congruences in characteristics three
and five. The type imposed at three allows us to remove $t$ last.
We apply the automorphy criterion of \cite[Theorem~1.4]{WS} to the
$2$-adic member of the resulting compatible system. Automorphy
then passes back across each congruence by \cite[Theorem~1.1]{DR},
even in the presence of monodromy.

\section{Compatible systems and congruences}\label{sec:systems}

All representations are continuous. We enlarge coefficient fields
as necessary and take reductions on stable lattices. In every local
lifting problem we keep the actual restriction of the global
residue, including its extension classes.

At three put $\TT=\theta\oplus\theta^2\oplus\theta^3\oplus\theta^4$
with $\theta$ tame of order five. Since $3$ has order four modulo
five, this type extends to a bounded irreducible Weil representation
into $\Sp_4(\mathbf C)$ by pairing opposite lines and letting
Frobenius act by a signed cycle with fourth power $-1$.

By \cite[Theorem~1.4]{WS} it suffices to obtain a representation
$Y:G_\Q\to\GSp_4(\bQ_2)$ of multiplier $\eps_2^{-3}$ unramified
outside two and three, with type $\TT$ and zero monodromy at
three, potentially crystalline with distinct weights at two, and
automorphic as a polarized pair over a finite totally real Galois
extension of $\Q$. Denote this set by $\cY$.

\paragraph{The return across a congruence.}
Let $\ell$ be odd and $\mu=\eps_\ell^{-3}$. Suppose
$V:G_\Q\to\GSp_4(\bQ_\ell)$ is finitely ramified, regular de Rham
at $\ell$, with multiplier $\mu$ and adequate, absolutely irreducible
residual image on $G_{\Q(\zeta_\ell)}$. If $(V',\mu)$ is automorphic
and $\bar V'\simeq\bar V$, then $(V,\mu)$ is automorphic by
\cite[Theorem~1.1]{DR}. Indeed $\zeta_\ell\notin\Q$, the symplectic
form polarizes $V$, and $(V',\mu)$ lifts the full residual pair.
This implication requires no condition on the monodromy of either
member.

\paragraph{Potential automorphy and compatibility.}
For any such residual pair, \cite[Theorem~3.1.2]{BLGGT} gives an
automorphic lift over a totally real Galois extension $E/\Q$
disjoint from any prescribed finite extension. The theorem specifies the multiplier
modulo $\ell$. Its proof \cite[p.~550]{BLGGT} gives the pair
$(\pi,1)$, so the lift itself has multiplier $\mu=\eps_\ell^{-3}$.
For a given $V$, avoid the compositum of
$D_0=\Q^{\ker\bar V}(\zeta_\ell)$ and the field cut out by the
component group of its algebraic monodromy group. The cyclotomic
residual image is unchanged and $\zeta_\ell\notin E$. Thus
\cite[Theorem~1.1]{DR} gives automorphy of $(V,\mu)$ over $E$.

The restriction to $G_E$ is absolutely irreducible by reduction.
By \cite[Lemma~2.6]{WS}, $V$ belongs to a regular strictly pure
compatible system. The Frobenius semisimplified Weil--Deligne
parameters agree even at the coefficient prime. We call a prime
\emph{good} if the type is trivial and monodromy is zero. At a good
prime the matching member is crystalline. By comparison of good
Frobenius polynomials and semisimplicity, every member $W$ satisfies
$W^\vee\otimes\eps^{-3}\simeq W$ and $\det W=\eps^{-6}$.
We check the alternating sign when needed. The same comparison
with the system attached to a cuspidal representation transports
automorphy between members over a fixed field.

\paragraph{Changing the type at the coefficient prime.}
There is a regular crystalline symplectic lift of
$\bar V|_{G_{\Q_\ell}}$ with multiplier $\mu$. At $\ell=3$ we
may also prescribe a regular potentially crystalline lift of
type $\TT$ with the same multiplier. To see this even when $V$ has
nonzero monodromy, use \cite[Lemma~2.6(1)]{WS} to descend from $E$
to an intermediate field with a place of completion $\Q_\ell$.
If necessary double its degree by a real quadratic extension split
at this place and disjoint from the residual field over the
intermediate field. Base change stays cuspidal by residual
irreducibility. The assertion follows from the \emph{last} case of
\cite[Proposition~5.2]{WS}, for an automorphic pair over a totally
real field of even degree. By Schur's lemma the global residual identification preserves
the pairing up to scalar. After extending coefficients
we rescale and lift a symplectic basis.

\section{Lifts on prescribed components}\label{sec:lift}

\begin{prop}\label{prop:lift}
Let $\ell$ be odd and let $\bar V:G_\Q\to\GSp_4(\bF_\ell)$ have
multiplier $\bar\eps_\ell^{-3}$ and adequate, absolutely irreducible
image on $G_{\Q(\zeta_\ell)}$. Let $S$ be a finite set containing
$\ell$ and the ramified primes of $\bar V$. At each prime of $S$ choose a nonempty geometric
component of the framed symplectic lifting ring with $\ell$ inverted,
multiplier $\mu=\eps_\ell^{-3}$ and fixed inertial type. At $\ell$
prescribe regular Hodge type and zero monodromy. Away from $\ell$
one may also impose zero monodromy. There is a symplectic lift on
these components unramified outside $S$. It is automorphic over a
totally real Galois extension and belongs to a strictly pure
compatible system with the same self-duality as in
Section~\ref{sec:systems}.
\end{prop}

\begin{proof}
We adapt \cite[Proposition~6.1]{WS} to start with $\bar V$ and
to allow monodromy away from $\ell$.

\emph{An automorphic lift for the unitary problem.}
Take the automorphic lift over $E$ of Section~\ref{sec:systems},
avoiding $D_0=\Q^{\ker\bar V}(\zeta_\ell)$. We require no
crystallinity of this lift. Enlarge $S$ to $S'$ by the rational
primes below its ramification. Choose an imaginary quadratic field
$J$ split at $S'$ and disjoint from $ED_0$. By weak approximation choose a real quadratic field $B_0$
with the local square classes of $J$ at the primes ramified in $J$
and ramified at a fresh prime unramified in $EJD_0$. Put
\[
           F^+=EB_0,\qquad F=F^+J .
\]
Then $[F^+:\Q]$ is even, $F/\Q$ is Galois and disjoint from $D_0$,
and $F/F^+$ is unramified at finite places and split above $S'$.
In particular $\zeta_\ell\notin F$ and the cyclotomic residual image
is unchanged.

The automorphic lift stays cuspidal over $F$ by residual
irreducibility and soluble base change \cite[Lemma~2.2.2]{BLGGT}.
Section~3 of \cite{DR} requires only conditions (i)--(iii) of
its Lemma~2.1. Use this lift for both representations, taking all
places of $F^+$ above $S'$. The multiplier there is $\mu$, since $\delta_{F/F^+}^{\,4}=1$.
For the auxiliary place of \cite[\S3]{DR} choose a place over a
new odd rational prime split completely in $F$, and add that prime
to $S'$. By \cite[Proposition~3.1]{DR} the residual pair over $F$
has an automorphic lift with the same multiplier, unramified
outside $S'$ and crystalline above $\ell$, with automorphic
representation unramified above $\ell$. This lift is potentially
diagonalizable by \cite[Theorem~1.1]{DF}.

\emph{The prescribed components.}
As in \cite[Proposition~6.1 and Remark~B.2]{WS}, let $R$ be
the global symplectic deformation ring over $\Q$ with the given
components and multiplier, imposing the unramified condition at
$S'\setminus S$. Use reduced flat closures throughout.
The local framed dimensions are
$10$ away from $\ell$ and $14$ at $\ell$
\cite[Theorems~3.3.2 and~3.3.7]{BG}. Where imposed, zero monodromy
cuts out a union of components \cite[p.~366, before Theorem~3.3.7]{BG}.
Thus $\dim R\ge1$ by \cite[Proposition~4.2.6]{BG}. Indeed complex
conjugation has complementary Lagrangian eigenspaces, so its
invariants on $\mathfrak s=\mathfrak{sp}_4(k)$ have dimension four,
the dimension of the flag variety. The trace form is perfect on
$\mathfrak s$ and the invariants of $\mathfrak s$ and its dual
twist vanish by absolute irreducibility over $\Q(\zeta_\ell)$.
Here $k$ is the residue field.

At every place of $F^+$ above $S'$ choose a place of $F$ and a
framed $\GL_4$ component containing the image of the corresponding
symplectic component under restriction. This image is irreducible.
At $\ell$ the restricted components are potentially crystalline
and \cite[Theorem~1.1]{DF} applies. The resulting unitary ring
$R_U$ with multiplier $\mu$ is finite over the coefficient integers
by the proof of \cite[Theorem~5.2.1]{BG}, taking both CM fields
equal to $F$ and including infinity. Indeed $\ell\nmid4$,
$\mu(c)=-1$ gives oddness and the discrete series condition, the
cyclotomic residual image is adequate and the preceding lift supplies
the automorphic hypothesis. The residual polarizations agree up to
equivalence by absolute irreducibility.
The proof in \cite{BG} produces an automorphic point on the chosen
components before applying \cite[Theorem~2.3.2]{BLGGT}.

Restriction gives a surjection $R_U\to R$ as in \cite{WS}.
On tangent spaces, after forgetting the polarization, it is
restriction on $H^1$ with coefficients in $\mathfrak s$ followed
by the inclusion into $\End_k(\bar V)$. Restriction is injective
since $\mathfrak s^{G_F}=0$, and $X\mapsto(X-X^*)/2$ splits the
inclusion, with $*$ the symplectic adjoint. Now apply Nakayama's
lemma and completeness. Thus $R$ is finite of positive dimension
and has a characteristic zero point. Section~\ref{sec:systems}
gives the remaining assertions.
\end{proof}

\begin{rem}\label{rem:mono}
For the first application we have only $\rb$. By
\cite[Theorem~4.1.14]{Lee} choose a regular crystalline symplectic
lift $R$ at $p$. Its multiplier $\nu(R)$ is crystalline, so
$\nu(R)\eps_p^3=\unr(b)\eps_p^a$ with $\unr(b)$ unramified
sending Frobenius to $b$. Trivial reduction gives $p-1\mid a$ and
$b\equiv1$. Thus
\[
  R_0=R\otimes\unr(b^{-1/2})\eps_p^{-a/2},\qquad
  \bar\delta=\bar\eps_p^{-a/2},
\]
with the square root congruent to one, gives multiplier
$\eps_p^{-3}$ and residue $\rb\otimes\bar\delta$. The global
character $\bar\delta$ is at most quadratic and trivial on
$G_{\Q(\zeta_p)}$. Its Teichm\"uller lift $\delta$ is unramified
away from $p$. We undo this single twist at the end.
\end{rem}

\section{A prime with regular monodromy}\label{sec:image}

Write $\Phi$ for arithmetic Frobenius and $D$ for monodromy.

\begin{lem}\label{lem:progression}
Let $v\ne\ell$. On a geometric component of trivial type in
Proposition~\ref{prop:lift} containing a point with $D^3\ne0$,
the eigenvalues of $\Phi$ are $\eta v^{-j}$ for $0\le j\le3$,
with $\eta\in\{1,-1\}$ constant on the component. At every pure point $D^3\ne0$.
\end{lem}

\begin{proof}
Inertia is unipotent, so up to scale $D$ is the logarithm of a
tame generator, a polynomial of degree at most three. On the dense
open set where $D^3\ne0$, the relation $\Phi D\Phi^{-1}=vD$
gives a progression $b,bv,bv^2,bv^3$ on the successive quotients
of the monodromy flag. Duality pairs the outer terms, since
$x\mapsto v^{-3}/x$ reverses the progression. Thus $b^2v^3=v^{-3}$.
The coefficients of the characteristic polynomial are regular
functions taking finitely many values on this open set. Hence they
are constant on the component.

At a pure point all monodromy strings have the same geometric
mean of absolute values, necessarily $v^{-3/2}$. The string
containing $\eta$ must therefore reach $\eta v^{-3}$. Its four
terms exhaust the spectrum.
\end{proof}

Continue to write $\rb$ for the twist of Remark~\ref{rem:mono}.
By Chebotarev choose a prime $u$ split completely in
$\Q^{\ker\rb}(\zeta_p)$. Take $u-1$ larger than $24$, $p$, every
ramified prime of $\rb$ and the constant $d(4)$ of
\cite[Theorem~2.2]{KLS}. The local residue is trivial and
$u\equiv1\bmod p$.
In a basis $e_0,\ldots,e_3$ pair $e_0,e_3$ with value $1$ and
$e_1,e_2$ with value $-1$, all other pairings being zero or given
by alternation. Set
\[
  \Phi e_j=u^{-j}e_j,\qquad
  Xe_j=e_{j-1}\ (j>0),\qquad Xe_0=0,\qquad
  \tau=\exp(pX).
\]
Here $\Phi$ and $\tau$ give Frobenius and a tame generator, with
wild inertia trivial. Indeed $X$ is skew adjoint, $\Phi$ has
multiplier $u^{-3}$ and $\Phi\tau\Phi^{-1}=\tau^u$.
Since $p^j/j!\in p\Z_p$ for $1\le j\le3$, this lifts the trivial
residue even at $p=3$. Its monodromy is regular.

Let $S$ consist of $2,3,5,u,p$ and the ramified primes of $\rb$.
Use Proposition~\ref{prop:lift} with a component through this point at $u$,
$R_0$ of Remark~\ref{rem:mono} at $p$, the lifts of
Lemma~\ref{lem:rank2} at the other ramified primes and the
unramified condition elsewhere. Denote the system by $\cW$.

\begin{prop}\label{prop:density}
There is a set of rational primes of Dirichlet density one
such that for each $N$ in this set and each coefficient place
above $N$, the reduction $\overline W_N$ of $\cW$ is absolutely
irreducible on $G_{\Q(\zeta_N)}$ and has a perfect alternating
pairing with multiplier $\bar\eps_N^{-3}$.
\end{prop}

\begin{proof}
The parameter at $u$ is pure by \cite[Theorem~2.1.1(2)]{BLGGT}
over the field of automorphy. Purity descends since restriction
raises the Frobenius eigenvalues to the residue degree and leaves
the monodromy filtration unchanged. Lemma~\ref{lem:progression}
and the chosen point give one block with eigenvalues
$1,u^{-1},u^{-2},u^{-3}$. For every $N\ne u$ the $N$-adic member
is semisimple globally, and any decomposition would split this
block. This proves absolute irreducibility in characteristic zero.
Residual irreducibility on $G_{\Q(\zeta_N)}$ for a set of density
one follows from \cite[Proposition~5.3.2]{BLGGT}.

The pairing from Section~\ref{sec:systems} is alternating. Otherwise
it would be symmetric by irreducibility, and
$\langle x,D^3y\rangle$ would be an alternating form of rank one
since $D$ is skew adjoint. Scale the pairing to be integral and
nonzero on reduction. Its residual radical is invariant and
therefore zero.
\end{proof}

\section{A tame type controlling the residual images}\label{sec:t}

Put $d=u-1$. Let $K$ be the compositum of all Galois extensions
of $\Q$ of degree at most $d$ unramified outside $S$ and infinity.
It is finite by Hermite--Minkowski and contains $\Q(\zeta_{24})$
and $\Q(\zeta_r)$ for every $r\in S$, including $r=u$.

\begin{lem}\label{lem:t}
For arbitrarily large $N$ as in Proposition~\ref{prop:density}
and any fixed place above $N$, there is a prime $t>N$ splitting
completely in $K$ such that $\bar t$ has order four modulo $N$
and $\overline W_N(\Frob_t)$ has eigenvalues $1,\bar t,-1,-\bar t$.
\end{lem}

\begin{proof}
Every element of $\operatorname{Gal}(K/\Q)$ has order dividing
$M=\operatorname{lcm}(1,\ldots,d)$, as one sees by restriction
to each constituent field. Since $u\nmid M$, the conditions
\[
        N\equiv1\pmod{4M},\qquad \left(\frac{N}{u}\right)=-1
\]
define a set of Dirichlet density $1/(2\varphi(4M))$ by the
Chinese remainder theorem and Dirichlet's theorem. Intersecting
with the set of density one in Proposition~\ref{prop:density}
leaves this density unchanged. Choose $N>u$ in the intersection
and fix any place above $N$. With $m=(N-1)/4$ we have $M\mid m$
and $i=\bar u^m$ satisfies $i^2=-1$ by quadratic reciprocity
and Euler's criterion.

Choose any arithmetic Frobenius lift $\Phi_u$ at $u$. Even though
$u$ ramifies in $K$, $\Phi_u^m$ fixes $K$. It acts on $\zeta_N$
by $i$ and has residual eigenvalues $i^{-j}$ for $0\le j\le3$,
since inertia acts trivially on the quotients of the monodromy
flag. Apply Chebotarev to its conjugacy class in the compositum
of $K$, $\Q(\zeta_N)$ and the field cut out by $\overline W_N$.
This gives $t>N$ with $\bar t=i$ and the required eigenvalues.
\end{proof}

Fix a primitive $N$-th root $\zeta$. Let $\TT_t$ be the tame type
with eigenvalues $\zeta^{t^j}$, $0\le j\le3$, on a tame generator
at $t$. Lemma~\ref{lem:four} below gives a lift of this type for
the unramified residue of Lemma~\ref{lem:t}, with prescribed
multiplier $\eps_N^{-3}$. We will use the same construction at two.

\begin{lem}\label{lem:irr}
Suppose a system as in Section~\ref{sec:systems} has type $\TT_t$
at $t$. For $\ell\notin\{N,t\}$ its $\ell$-adic member and its
reduction are absolutely irreducible at $t$ and have perfect
alternating pairings with the prescribed multipliers.
The same holds for type $\TT$ at three when $\ell\notin\{3,5\}$.
\end{lem}

\begin{proof}
In either case the four inertia characters are distinct even on
reduction and Frobenius permutes them transitively. Monodromy preserves
each line and is nilpotent, hence zero. Transitivity gives absolute
irreducibility. Write $v$ for the
prime in question. A vector $x$ on one line pairs nontrivially
with $\Phi^2x$ on the opposite line. The determinant of the
cycle gives $\Phi^4=-v^{-6}$. Applying $\Phi^2$ to the pair gives
$\langle\Phi^2x,x\rangle=-\langle x,\Phi^2x\rangle$.
Thus the global pairing is alternating by irreducibility.
Scale as in Proposition~\ref{prop:density}.
\end{proof}

\begin{prop}\label{prop:control}\label{lem:image}\label{lem:adequate}
Take $N$ sufficiently large in Lemma~\ref{lem:t}. For every system
as in Lemma~\ref{lem:irr} of type $\TT_t$ at $t$ and good outside
$S\cup\{t\}$, and every odd $r\in S$, the residual image on
$G_{\Q(\zeta_r)}$ is absolutely irreducible and adequate.
\end{prop}

\begin{proof}
Let $\Gamma$ be the full residual image at $r$. Since $t$ splits
in $K$, we have $t\equiv1\bmod r$. Thus Frobenius at $t$ has
fourth power $-1$ by Lemma~\ref{lem:irr}. Inertia has order $N$
and together with $-1$ generates $C_{2N}$. Frobenius acts on
inertia by $t$, of order four modulo $N$. Hence the quotient by
$C_{2N}$ is cyclic of order four and acts faithfully on inertia.
Since $N\equiv1\bmod4$ by the choice in Lemma~\ref{lem:t},
the local image is of type $(4,N)$ in the sense of \cite[\S2]{KLS}.

Every quotient of $\Gamma$ of order at most $d$ kills inertia at
$t$ since $N>d$. Its field is unramified outside $S$ and infinity,
as $r\in S$, and so lies in $K$. Since $t$ splits in $K$, the
whole local group lies in the kernel of every such quotient.
As $d>d(4)$, for sufficiently large $N$ we may apply
\cite[Theorem~2.2 and Corollary~2.6]{KLS}. The projective image
is conjugate to $\PSp_4(k)$ or $\PGSp_4(k)$ for $k=\F_{r^a}$. After conjugation $\Gamma$ lies in
$\bF_r^\times\GSp_4(k)$ and contains a scalar multiple of every
element of $\Sp_4(k)$. Taking commutators and using perfectness
gives $[\Gamma,\Gamma]=\Sp_4(k)$. The image on $G_{\Q(\zeta_r)}$
contains this group since the cyclotomic quotient is abelian. The
index is prime to $r$ since the projective index is at most two
and the scalars have order prime to $r$.

The ratios of the inertia eigenvalues at $t$ give projective
order $N$. Since $N$ is odd, it divides
$|\Sp_4(k)|=r^{4a}(r^{2a}-1)(r^{4a}-1)$, hence $r^{4a}-1$.
For fixed $r$ the natural representation of $\Sp_4(\F_{r^a})$
is adequate for all sufficiently large $a$ by
\cite[Theorem~11.5(ii)]{GHT2}, applied to the connected group
$\Sp_4$ over $\F_r$. We can meet all these bounds since $S$ is
fixed before $N$. Adequacy passes to the cyclotomic image by
injectivity of restriction on $H^1$ for this index, both for the
trivial module and for the trace zero endomorphisms. The semisimple
elements of the subgroup already span the endomorphism algebra.
\end{proof}

\section{Lifting the local representations}\label{sec:mono}

Let $v\ne\ell$ be primes, $\ell$ odd. We work with a given continuous
$\bar U:G_{\Q_v}\to\GSp_4(\bF_\ell)$ of unramified multiplier.
We prescribe any unramified lift of its multiplier. All lifts are on
lattices with the given reduction and form. Write $\mathcal O$ for
the integers in a sufficiently large finite coefficient extension.

\begin{lem}\label{lem:rank2}
There is a symplectic lift of $\bar U$. For $v=2$ and $\ell=3$ we
can take one with finite inertia, or one whose inertia is a quadratic
or trivial character times a regular unipotent action.
In the latter case the character extends to $G_{\Q_2}$.
\end{lem}

\begin{proof}
Let $H$ be the kernel of the tame projection $I\to\Z_\ell$ on
inertia. Divide out by the kernel on $H$, so that $H$ is finite
of order prime to $\ell$. A Sylow pro-$\ell$ subgroup of $I$
maps isomorphically to $\Z_\ell$. By conjugacy we can choose an
arithmetic Frobenius $\Phi$ normalizing it. For a generator $\tau$
we then have
\[
       I=H\rtimes\langle\tau\rangle,\qquad
       \Phi\tau\Phi^{-1}=\tau^v .
\]
Here subgroups are closed and the unramified quotient splits by
lifting Frobenius.

\emph{The inertia modules.}
Write the residual space as $\bigoplus_W W\otimes M_W$ for distinct
irreducible $H$-modules $W$. Every $W$ is fixed up to isomorphism by
$\tau$. Otherwise the only possible orbit is a triple of characters
when $\ell=3$. Duality commutes with the cycle and must fix each
character. Each would then have even multiplicity by alternation.

We have $\ell\nmid\dim W$. Indeed, averaging a rank one idempotent
on $W$ over $H$ gives a scalar of trace one by Schur's lemma.
Since $|H|$ is a unit and $\mathcal O[H]$ is a product of matrix
algebras, $W$ lifts uniquely up to isomorphism.

Extend the lift to $I$ by the unique intertwiner for $\tau$ of
$\ell$-power order and determinant one. Indeed, normalize an
intertwiner $B$ to determinant one. If $\tau$ acts on $H$ with
order $\ell^a$, then $B^{\ell^a}$ is scalar of order dividing
$\dim W$. The $\ell$-part of $B$ therefore induces the same action.
Two choices differ by a scalar of order dividing $\dim W$ and of
$\ell$-power order, hence coincide.
The same construction over the residue field shows that these
extensions commute with reduction, duality and transport by $\Phi$.
The remaining action of $\tau$ on $M_W$ is unipotent.

Lift a block of length $h$ on $M_W$ by multiplication by $z$ on
$\mathcal O[z]/(z-1)^h$. For $(v,\ell)=(2,3)$ and nonscalar $H$,
all multiplicities are at most two, since a character of multiplicity
at least three would be self-dual of even multiplicity. In this case
replace each block of length two by $\mathcal O[z]/(z^2+z+1)$.
This gives finite inertia. Both constructions give continuous actions.

\emph{The form and Frobenius.}
Every residual isomorphism to the dual or to the module transported
by $\Phi$ lifts. Indeed the intertwiners of the irreducible factors
lift by averaging over $H$ and the normalization just given.
On the multiplicity spaces the block lengths agree, since inversion
and raising to $v$ preserve them. The substitutions $z\mapsto z^{-1}$
and $z\mapsto z^v$ act on the lifted blocks. Each block is self-dual
by the perfect pairing given by the coefficient of $z^{h-1}$ in
$x(z^{-1})y(z)$ modulo the defining polynomial. For unipotent blocks
a map from length $i$ to length $j$ sends $1$ to any multiple of
$(z-1)^{\max(j-i,0)}$, so all such maps lift. In the finite
construction each multiplicity space uses a single block length
and one lifts matrices over the common block ring.

Antisymmetrize a lifted pairing by dividing the difference by two.
It is perfect by reduction. If $A$ lifts the Frobenius intertwiner,
$\dagger$ denotes adjoint and $\nu$ is the prescribed multiplier at
$\Phi$, then $P=\nu^{-1}A^\dagger A$ centralizes inertia, is
self-adjoint and reduces to one. Replace $A$ by $AP^{-1/2}$ using
the integral binomial series. This corrects the multiplier. A
symplectic basis lifts by smoothness.

\emph{Scalar $H$ at $(2,3)$.}
Its character has order dividing two and extends by sending
$\tau,\Phi$ to one. Twist it away. Put $\bar T=\bar U(\tau)$.
The possible partitions are $(1^4),(2,1,1),(2,2),(4)$. Indeed
$\bar X=\bar T-\bar T^{-1}$ is skew adjoint with the same block lengths,
and $\bar X^2$ has even rank since $\langle x,\bar X^2 y\rangle$ is
alternating. For $(4)$ use the unipotent lift, and for $(1^4)$
and $(2,2)$ use the finite construction above.

For $(2,1,1)$ we lift $\bar X=2(\bar T-1)$ to a
skew adjoint $X$ with $X^2=-3$, the identity satisfied by
$\zeta_3-\zeta_3^{-1}$. Since $\bar X$ is skew adjoint of rank one,
$\bar X x$ is a nonzero constant times $\langle x,e\rangle e$ for a generator
$e$ of its image. The relation $\bar\Phi\bar X\bar\Phi^{-1}=-\bar X$
gives $\bar\Phi e=\lambda e$ and $\bar\nu=-\lambda^2$.

The generalized eigenspaces for $\lambda$ and $-\lambda$ are
perfectly paired and each is isotropic. On the orthogonal
complement of their sum inertia acts trivially, so we lift Frobenius
there by smoothness. On the sum
use dual bases starting with $e$ on the first space. In these bases
\[
  \bar X=\begin{pmatrix}0&\bar C\\0&0\end{pmatrix},\qquad
  \bar\Phi=\operatorname{diag}(\bar A,\bar\nu\bar A^{-t}),
\]
where $\bar C=(\bar c)$ or $\operatorname{diag}(\bar c,0)$ with
$\bar c\ne0$. We lift so that $ACA^t=-\nu C$. When $\bar C$ has size one
take $C=(c)$ lifting $\bar C$ and $A=(x)$ with $x^2=-\nu$,
$x\equiv\lambda$. For size two write
$\bar A=\left(\begin{smallmatrix}\lambda&\bar y\\0&\lambda\end{smallmatrix}\right)$.
Lift $\bar c,\bar y$ to $c,y$ and choose $w$ with $w^2=3$. Put
\[
 C=\operatorname{diag}(c,w),\qquad
 A=\begin{pmatrix}x&y\\-wy/c&x\end{pmatrix},\qquad
 x^2=-\nu-wy^2/c,\quad x\equiv\lambda .
\]
In both cases Hensel's lemma gives $x$ and $3C^{-1}$ reduces to zero. Put
\[
 X=\begin{pmatrix}0&C\\-3C^{-1}&0\end{pmatrix},\qquad
 \Phi=\operatorname{diag}(A,\nu A^{-t}),\qquad T=(X-1)/2 .
\]
Then $X$ is skew adjoint, $X^2=-3$ and $\Phi X\Phi^{-1}=-X$.
Thus $T$ reduces to $\bar T$, satisfies $T^2+T+1=0$ and has
$T^\dagger=T^{-1}=\Phi T\Phi^{-1}$. Restore the quadratic twist.
\end{proof}

\begin{lem}\label{lem:four}
Suppose $q=v\bmod\ell$ has order four, inertia is unipotent
on $\bar U$ and $\bar\Phi$ has eigenvalues $cq^a$, $0\le a\le3$.
For any primitive $\ell$-th root $\zeta$ there is a symplectic lift
with the prescribed multiplier, trivial wild inertia and eigenvalues
$\zeta^{v^a}$, $0\le a\le3$, on a tame generator.
\end{lem}

\begin{proof}
To linearize the action of Frobenius, let $i$ be the fourth root
of unity lifting $q$ and take $\zeta\in\mathcal O$. Put
\[
 A=\mathcal O[z]\Big/\prod_{a=0}^3(z-\zeta^{v^a}),\qquad
 \sigma(z)=z^v,\qquad
 \alpha=\tfrac14\sum_{a=0}^3i^{-a}\sigma^a(z).
\]
On the four roots, hence in the $\mathcal O$-free algebra $A$,
we have $z^\ell=1$, $\sigma^2(z)=z^{-1}$
and $\sigma^4=1$. Thus $\sigma(\alpha)=i\alpha$.
Modulo the maximal ideal $\mathfrak m$ we have $(z-1)^4=0$ and
$\bar\alpha\equiv z-1\bmod (z-1)^2$. Hence $1,\alpha,\alpha^2,\alpha^3$
form a basis by Nakayama's lemma. Thus $A^\sigma=\mathcal O$
and $\alpha^4=\Delta\in\mathfrak m$. We have $\Delta\ne0$ since the generic
fibre is reduced.

Wild inertia acts trivially on $\bar U$. Sending $z$ to the given
tame matrix $\bar T$ defines a map from $A/\mathfrak m A$ since
$(\bar T-1)^4=0$. Conjugation by $\bar\Phi$ and adjoint on its
image are induced by $\sigma$ and $\sigma^2$. Thus the image
$\bar X$ of $\alpha$ is nilpotent, skew adjoint and sends the
$cq^a$-line to the $cq^{a+1}$-line, with indices modulo four.

Paired indices have fixed sum modulo four since the product
of their eigenvalues is the multiplier. This sum is odd since
no line can pair with itself. Renumber cyclically so the sum is three,
changing $c$ accordingly. Take $\langle e_0,e_3\rangle
=\langle e_1,e_2\rangle=1$. Write $\bar Xe_a=\bar n_a e_{a+1}$.
Then $\bar n_2=-\bar n_0$ and $\prod_a\bar n_a=0$.
With $\nu$ the prescribed multiplier at Frobenius, lift by
\[
 \Phi e_a=\beta i^a e_a,\quad \beta^2=\nu i^{-3},\quad
 \beta\equiv c,\qquad Xe_a=n_a e_{a+1},\quad
 n_2=-n_0,\quad\prod_a n_a=\Delta .
\]
Hensel's lemma gives $\beta$. Lift nonzero entries by units and
replace each zero by the same variable $x$, respecting the sign
at index two. The product is $b x^r$ for a unit $b$ and $r>0$.
Take $x=(\Delta/b)^{1/r}$ after extending coefficients.

Now $X^4=\Delta$, $X^\dagger=-X$ and $\Phi X\Phi^{-1}=iX$.
Sending $\alpha$ to $X$ defines a representation of $A$.
The image $T$ of $z$ reduces to $\bar T$ and satisfies
$T^\ell=1$, $T^\dagger=T^{-1}$ and $\Phi T\Phi^{-1}=T^v$.
Since every $n_a$ is nonzero, $e_0$ is cyclic over the fraction
field. The representation there is the regular representation of
the generic fibre, so $T$ has precisely the asserted eigenvalues.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Choose $N,t$ as in Lemma~\ref{lem:t} with $N$ large enough for
Proposition~\ref{prop:control}. The $N$-adic member of $\cW$ is
crystalline. Its cyclotomic residual image is absolutely irreducible
by Proposition~\ref{prop:density}, hence adequate by
Remark~\ref{rem:hyp}. Apply Proposition~\ref{prop:lift} at $N$,
keeping this crystalline point and using Lemma~\ref{lem:four}
to impose $\TT_t$ at $t$.

At each step include the coefficient prime and all old and new
ramified primes. Where no change is specified take a component
through the old point, imposing zero monodromy whenever it vanishes
there. The systems remain good outside $S\cup\{t\}$ and retain
$\TT_t$ until the last congruence. Thus Proposition~\ref{prop:control}
allows us to apply Section~\ref{sec:systems} and
Proposition~\ref{prop:lift} at all odd primes of $S$.

\paragraph{The congruences at three and five.}
At three prescribe $\TT$. At two apply Lemma~\ref{lem:rank2} to
the actual reduction modulo three. If the lift has finite inertia,
preserve this condition throughout. Otherwise twist locally by
the quadratic or trivial character $\chi$ of the lemma. The twisted
component has trivial type and contains a point with regular
monodromy. By Lemma~\ref{lem:progression} the twisted Frobenius
eigenvalues at two are $a,2a,4a,8a$ with $a=\pm1/8$.

Next prescribe crystallinity at five, keeping $\TT$ at three.
In the second case the same progression holds after twisting the
five-adic member at two, by compatibility. The reduction has
unipotent inertia and four distinct Frobenius eigenvalues.
Apply Lemma~\ref{lem:four} with $(v,\ell)=(2,5)$, restore $\chi$
and impose zero monodromy at two.

\paragraph{Removing the remaining primes.}
For each $r\in S$ greater than five at which the system is
still ramified, make the $r$-adic member crystalline at $r$.
This removes $u$. Finally take the $t$-adic member. By Lemma~\ref{lem:irr} its reduction is absolutely
irreducible at three. We have $(3/t)=1$ since $t\equiv1\bmod24$.
Thus the cyclotomic restriction is absolutely irreducible by
\cite[Lemma~7.1(1)]{WS} and adequate by Remark~\ref{rem:hyp}. Make the same crystalline
replacement at $t$.

\paragraph{Automorphy.}
The dyadic member $Y$ is unramified outside two and three.
At three the type $\TT$ gives zero monodromy and an alternating
pairing of multiplier $\eps_2^{-3}$ by Lemma~\ref{lem:irr}.
At two, compatibility and zero monodromy give potential
crystallinity with distinct weights. Over the totally real Galois
field of automorphy of the last lift, $Y$ belongs to the same
automorphic system. Thus $Y\in\cY$ and \cite[Theorem~1.4]{WS}
gives automorphy over~$\Q$.

We can now pass between members by
compatibility and back across each congruence by
\cite[Theorem~1.1]{DR} as in Section~\ref{sec:systems}, even in
the presence of monodromy.
We recover automorphy of the first lift. Twisting by
$\delta^{-1}$ preserves the multiplier and gives an automorphic
lift of the original $\rb$.\qed

\subsection*{AI disclosure}
ChatGPT (OpenAI) was used to develop and simplify arguments, check
local calculations and references, and assist with the exposition.
Claude (Anthropic) helped draft a separate review of the manuscript.

\bigskip
\begingroup\small
\setlength{\parindent}{0pt}
\newcommand{\contact}[3]{\begin{minipage}{\linewidth}
\textsc{#1}\\#2\\\href{mailto:#3}{\texttt{#3}}\end{minipage}\par\vspace{1em}}
\contact{Lassina Demb\'el\'e}
{Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom}
{lassina.dembele@kcl.ac.uk}
\contact{Luis V. Dieulefait}
{Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona,
08007 Barcelona, Spain, and Centre de Recerca Matem\`atica (CRM),
08193 Bellaterra, Spain}
{ldieulefait@ub.edu}
\contact{Nuno Freitas}
{Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain}
{nuno.freitas@icmat.es}
\contact{Ariel Pacetti}
{CIDMA, Departamento de Matem\'atica, Universidade de Aveiro, 3810-193 Aveiro, Portugal}
{apacetti@ua.pt}
\endgroup

\begingroup
\small
\begin{thebibliography}{BLGGT}
\setlength{\itemsep}{1pt}
\setlength{\parsep}{0pt}
\bibitem[BLGGT]{BLGGT} T.~Barnet-Lamb, T.~Gee, D.~Geraghty and R.~Taylor,
\emph{Potential automorphy and change of weight}, Ann. of Math. (2) \textbf{179}
(2014), 501--609.
\bibitem[BG]{BG} R.~Bellovin and T.~Gee, \emph{$G$-valued local deformation rings and
global lifts}, Algebra Number Theory \textbf{13} (2019), 333--378.
\bibitem[DDFP]{WS} L.~Demb\'el\'e, L.~V.~Dieulefait, N.~Freitas and A.~Pacetti,
\emph{Serre modularity over real quadratic fields},
\href{https://hexagonmath.org/pdf/2611.00071v4}{Hexagon 2611.00071v4},
19 December 2026.
\bibitem[DF]{DF} L.~V.~Dieulefait and N.~Freitas,
\emph{Potentially crystalline representations are potentially diagonalizable},
\href{https://hexagonmath.org/pdf/2612.04350v1}{Hexagon 2612.04350v1}.
\bibitem[DR]{DR} L.~V.~Dieulefait and N.~Freitas, \emph{Automorphy lifting for
regular de Rham representations},
\href{https://hexagonmath.org/2612.11483v2}{Hexagon 2612.11483v2}.
\bibitem[GHT]{GHT2} R.~M.~Guralnick, F.~Herzig and P.~H.~Tiep,
\emph{Adequate subgroups and indecomposable modules},
J. Eur. Math. Soc. \textbf{19} (2017), 1231--1291.
\bibitem[HT]{HT} F.~Herzig and J.~Tilouine, \emph{Conjecture de type de Serre
et formes compagnons pour $\GSp_4$}, J. Reine Angew. Math.
\textbf{676} (2013), 1--32.
\bibitem[KLS]{KLS} C.~Khare, M.~Larsen and G.~Savin, \emph{Functoriality and
the inverse Galois problem}, Compos. Math. \textbf{144} (2008), 541--564.
\bibitem[Lee]{Lee} H.~Lee, \emph{Emerton--Gee stacks, Serre weights, and
Breuil--M\'ezard conjectures for $\GSp_4$}, \mbox{\href{https://arxiv.org/abs/2304.13879v3}{arXiv:2304.13879v3}}.
\end{thebibliography}
\endgroup
\end{document}